\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amsthm}
\ifdefined\XeTeXrevision
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern,amssymb}
\fi
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={Direct Algebraic Adaptive Threshold CCA2 and Coherent Quantum-CCA2 Encryption Without External NIZKs or Decryption-Share Proofs from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Single-public-key threshold encryption with adaptive corruptions and coherent share and decryption queries},
  pdflang={en}
}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\fi
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\I}{\mathcal I}
\newcommand{\tagdata}{\mathfrak t}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\Gap}{\operatorname{gap}}
\newcommand{\CtCheck}{\mathsf{Check}}
\newcommand{\Read}{\mathsf{Read}}
\newcommand{\body}{\mathsf{body}}
\newcommand{\biblink}[2]{\mbox{\href{#1}{#2}}\kern.35pt}
\newcommand{\eprint}[1]{Cryptology ePrint Archive, Report~\biblink{https://eprint.iacr.org/#1}{#1}}
\newcommand{\doi}[1]{DOI:~\biblink{https://doi.org/#1}{#1}}
\title{Direct Algebraic Adaptive Threshold CCA2 and Coherent Quantum-CCA2 Encryption Without External NIZKs or Decryption-Share Proofs from Plain LWE\\[.65em]
\begin{minipage}{.95\linewidth}\centering\small
Scope: no externally assumed general-purpose NIZK, QA-NIZK, or NIWI primitive, no external CRS, no ROM/QROM, no noise flooding, and no decryption-share proofs --- using only a direct specialized algebraic consistency check.
\end{minipage}}
\author{Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}, Peiwei Wu}
\date{2027-01-02}

\begin{document}
\begingroup
\renewcommand{\LARGE}{\fontsize{16}{20}\selectfont}
\maketitle
\endgroup

\begin{abstract}
Two openings can yield the same share value yet give orthogonal answers
to a coherent query. We construct one-round threshold
encryption from polynomial-modulus plain learning with errors (LWE) in
which the server returns the opening itself, without a decryption-share
proof. A direct algebraic check on the ciphertext replaces an external
NIZK. A shared column and a parity constraint force every local key choice
at a given server to yield the same honest reply, byte for byte. For every
publicly accepted ciphertext, individually verified openings from any
quorum of distinct servers reconstruct the same message. No server retains
the private tag reader.

For one public key and an honest dealer with erasure, we prove adaptive
multi-challenge T-CCA2 and coherent T-qCCA2 security. Challenges and
corruptions are classical. The set of servers ever corrupted must stay below
threshold. Share and full decryption queries may be coherent. Each fixed
orientation uses one forward run of the adversary and one single-secret
decision-LWE instance. The final advantage factor is $K=16$ with zero
additive error in an explicit range that eventually covers every polynomial
query budget. Parameter sizes are polynomial but impractical.

Under honest public keys the check is computationally witness
indistinguishable for its own gap relation.
It fails auxiliary-input zero knowledge when genuine transport keys are
generated externally and held fixed.
\end{abstract}

\section{Result and security experiment}\label{sec:result}

Each server replies on its own. For each bit of its share it sends a vector
of integers. Anyone can subtract the public image of that vector from a
seal in the ciphertext to read the bit. For reconstruction, two verified
vectors giving the same bit are interchangeable. For a reduction that
changes the key a server retains, the vectors themselves matter. If two
keys give different vectors, or if just one rejects, the outputs on a blank
answer register at that address are orthogonal.

The sender therefore uses one physical column for all copies of an opening
coordinate. Rounding leaves at most two adjacent integers, and an even nonce
lets the low bit of a response distinguish them. The same check binds all
rows to one sharing polynomial. The public parameters belong to the
encryption key. Neither the tag-reading secret nor its enable bit is
part of a server's state.

\subsection{One public key and two forms of access}

Let $\lambda\ge1$ be the security parameter, $N\ge2$ polynomially bounded in
$\lambda$, and $1\le t\le N$. A trusted dealer distributes the permanent
states privately, erases all other private data and publishes one key.
Every algorithm takes the public key as input. Servers reply independently,
without preliminary communication. Fix one side $b\in\{0,1\}$ for the entire
indistinguishability experiment and let $p_b$ be the probability that the adversary outputs one.
The following calls may be interleaved adaptively.

\begin{description}
\item[Challenge.] On two messages $(m_0,m_1)$ in the message space, encrypt
$m_b$ with fresh coins. Return and log the exact ciphertext bytes. The
messages are vectors over the field defined in Section~\ref{sec:arithmetic}.
\item[Corruption.] Reveal the entire retained state at the requested index,
consistently on repeats. At all times the union of corrupted indices has
size less than $t$. A request exceeding this limit fails.
\item[Service.] A share request names an index, possibly corrupted, and a
ciphertext. A full decryption request names a ciphertext. Either returns
failure on an exact previous challenge. There is no retroactive exclusion.
A reused label, a changed signature or an altered component is subject only
to the ordinary public checks. Invalid requests fail. The adversary may
verify and combine its own posts locally.
\end{description}

In T-CCA2 all calls are classical. In T-qCCA2 challenges and corruptions
remain classical. At each fixed classical history the service is the clean
unitary
\[
 |r,z\rangle\longmapsto |r,z\mathbin{\oplus}\mathsf{answer}(r)\rangle .
\]
The operation, index and ciphertext in $r$ may all be in superposition and
entangled with reference registers. No service address is measured or logged.
Fixed-width encodings are unique, with distinct success and failure flags,
a zero payload on failure and zero padding for the shorter successful answer.
Full decryption has a fixed dummy index. Noncanonical extensions fail.
In particular the transformation includes the entire answer, not just its
decoded value. Let $Q$ bound challenge calls and $T_o$ bound service calls,
counting a multiplexed query once.

\begin{theorem}[Adaptive threshold CCA2 and coherent quantum CCA2]\label{thm:main}
For the single-public-key experiment just defined, the scheme of
Section~\ref{sec:scheme} is perfectly correct on every honest tape. For every
real key and every ciphertext passing $\CtCheck$, all honest servers succeed.
At each index their answer bytes are independent of the local key choice.
Every set of $t$ individually accepted answers at distinct indices gives the
same message, even for unbounded contributors.

For each $\sigma\in\{+1,-1\}$ there is a uniform reduction $\mathcal B_\sigma$
to the unconditioned plain decision-LWE law of Section~\ref{sec:arithmetic}.
For $Q,T_o\le 2^g$, in either access model,
\[
 \sigma(p_0-p_1)\le 16\Gap(\mathcal B_\sigma),\qquad
 |p_0-p_1|\le 16\max_{\sigma=\pm1}\Adv(\mathcal B_\sigma)+0 .
\]
Each reduction uses one input with one uniform secret, one forward execution
of the adversary and polynomial simulation overhead. The decision assumption
is classical or quantum, respectively, on the same classical samples.
The construction uses no externally assumed general-purpose NIZK, QA-NIZK, or NIWI primitive, no external CRS, no ROM/QROM, no noise flooding, and no decryption-share proofs --- using only a direct specialized algebraic consistency check.
\end{theorem}

The finite inequality holds for $Q,T_o\le 2^g$; the asymptotic security
claim applies to efficient adversaries, whose polynomial budgets eventually
lie in this range. The factor concerns advantage, not time. Neither machine
estimates the sign or runs both orientations.

No query bound enters key generation. We prove the
unconditional consistency assertion in Section~\ref{sec:soundness} and the
advantage inequality in Sections~\ref{sec:statistics}--\ref{sec:loss}.
The theorem does not cover malicious initialization, availability despite
withholding, a separate allowance of exact-challenge shares, independently
generated user keys or multi-user security.

\paragraph{What the consistency check proves.}
NIZK denotes noninteractive zero knowledge, QA-NIZK its quasi-adaptive
variant, and NIWI a noninteractive witness-indistinguishable proof. The
absence of external proof primitives or a separate common reference string
(CRS) is an architectural assertion. Our ciphertext fields themselves
certify a bounded-preimage promise problem. Section~\ref{sec:scope} proves
computational witness indistinguishability (WI) for honest public keys and a
failure of auxiliary-input zero knowledge for fixed external transports.
Both facts depend on the same parity bits.

\subsection{Earlier versions and proof strategy}

We first released this work on 2027-01-02~\cite{first,previous}.
Version 1.0.0 used multiple executions. Version 1.1.0 used a single
execution with a negligible additive remainder and
randomized share proofs. Here the replacement for a share proof is a raw
opening verified by subtraction. We keep the polynomial selector and adapt
the private authentication comparison of our earlier work
\cite{previous,signing,coherent}. We do not import the earlier variants of
setup or challenge exposure.

A hidden selector polynomial determines which local key each server retains.
We change its constant while all local key choices still give identical replies.
Only then do we change the encryption law. An issued tag now permits several
short representations of one column, so a ciphertext can encode both messages
in different slots. The retained slots still see the appropriate sharing.

We can no longer rely on agreement across slots: excluding an exact challenge
does not exclude its tag. A separate authentication argument lets us replace
the entire service by one that reads slot zero. One private comparison covers
all coherent addresses. The two sides then agree. We account for the small
statistical changes in the signed decision advantage rather than discarding them.

\subsection{Relation to prior work}\label{sec:prior}

The relevant distinctions are when corruptions may occur, which challenge
shares a server may release and how it certifies a reply. The threshold
schemes below are points of comparison, not premises of our proofs.

\paragraph{Adaptive noninteractive threshold encryption.}
Shoup--Gennaro~\cite{sg} gave noninteractive threshold CCA encryption in the
random-oracle model (ROM). Boneh--Boyen--Halevi~\cite{bbh} used identity-based
encryption to dispense with random oracles. Libert--Yung~\cite{ly} developed
a framework for adaptive corruption. The direct LWE precedent is
Devevey--Libert--Nguyen--Peters--Yung~\cite{dlnpy} (PKC 2021, ePrint 2021/630).
They already obtained adaptive noninteractive threshold CCA2 from LWE in
the standard model. Their construction uses gap-language NIZK and floods
partial decryptions, requiring a superpolynomial modulus-to-noise ratio and
a superpolynomial modulus at their error scale. We retain a gap between
completeness and soundness bounds, but enforce it by a specialized check
and return deterministic openings. The distinction is not priority for
adaptive lattice threshold CCA2 itself.

\paragraph{Thresholdization and simulation.}
Boneh, Gennaro, Goldfeder et al.\ (BGG+)~\cite{bgg} obtain a universal
thresholdizer from threshold fully homomorphic encryption, with applications
including CCA-secure public-key encryption. Ebrahimi--Yadav~\cite{ey}
(ASIACRYPT 2024) strengthen universal thresholdization. The lattice threshold
techniques of Agrawal--Stehl\'e--Yadav~\cite{asy} concern signatures.
Our construction is specific to encryption.

Micciancio--Suhl~\cite{ms}
obtain simulation-secure threshold PKE with polynomial modulus.
In Pilvi, Cini, Lai and Woo~\cite{pilvi} study simulation-based threshold Regev
encryption with small shares, partial challenge exposure and a query bound
for polynomial modulus. In particular, allowing different partial exposures
for different challenges is not the exclusion rule here. As emphasized by
Brzuska--Kloo\ss--Woo (BKW)~\cite{bkw}, indistinguishability and simulation,
static and adaptive corruption, and access to challenge shares are separate
choices. We prove an indistinguishability theorem for all corruption counts
below $t$, not a simulation theorem.

\paragraph{CCA security with polynomial moduli.}
Hwang et al.~\cite{hwang} analyze noninteractive threshold Regev encryption
from adaptive Hint-MLWE. Their game fixes the corrupted servers before key
generation (Fig.~1); choosing hint coefficients adaptively is different
from corrupting servers adaptively. Their CCA upgrade uses a
simulation-extractable NIZK. Zhang et al.~\cite{zhang}
give adaptive polynomial-modulus constructions in the ROM with polynomial
noise flooding and a bound on partial decryption queries. The Adamas PW03
preview~\cite{adamas} also targets one-round adaptive CCA security with
polynomial modulus, using structured lattices, NIZK and polynomial flooding.
For threshold key encapsulation, Lapiha--Prest~\cite{lp} combine BCHK+ and
Fujisaki--Okamoto techniques; Boudgoust et al.~\cite{blpp} exploit random
oracles to improve concrete sizes. Our unstructured LWE result avoids both
classical and quantum random oracles (ROM/QROM). Its sizes do not compete
with concrete threshold KEMs.

\paragraph{Setup, policies and compactness.}
Silent threshold encryption derives a group key from independently published
keys. Champion--Wu--Yamada (CWY)~\cite{cwy} use decomposed LWE and registered
functional encryption. Goyal--Yadugiri (GY)~\cite{gy} give statically secure
distributed policy encryption from specialized lattice assumptions in the ROM.
Afshar--Goyal--Yadugiri (AGY)~\cite{agy} study silent distributed encryption
and decentralized threshold FHE. LiSTEn~\cite{listen} uses programmable secret
sharing with static security in the programmable ROM. Cheslock--Nassar--Waters--Wu
(CNWW)~\cite{cnww} support adaptive weighted thresholds using subexponentially
secure witness encryption and LWE. None of silent assembly, policy succinctness
or arbitrary weights is a goal of our fixed-roster dealer model.

\paragraph{Quantum queries and loss.}
Boneh and Zhandry~\cite{bz} defined security against quantum decryption
queries. Alamati and Maram~\cite{am} give qCCA-secure PKE constructions,
including one from LWE. Here a query can select a server coherently, and a
later classical corruption reveals its actual state. Han--Liu--Wang--Gu
(HLWG)~\cite{hlwg} achieve almost-tight standard-model multi-user security
from LWE under adaptive corruption with loss quadratic in the security
parameter. Our constant is for multiple challenges under \emph{one threshold
public key}; it is not a multi-user improvement to their bound.

\section{Arithmetic and the decision assumption}\label{sec:arithmetic}

The server recovers an opening by rounding, but verification tests an exact
equality. The relevant scales are the error in a genuine column and the
spacing of the encoded integers.

\subsection{Parameters and encoding}

All logarithms are binary. Our parameters are
\begin{equation}\label{eq:params}
\begin{aligned}
 n&=\max(64,\lambda,N), & \ell&=\lceil\log_2 n\rceil, & R&=2^\ell,\\
 w&=512\ell, & q&=2^w=R^{512}, & E_0&=n^2,\\
 g&=nw, & M&=(n+1)w, & m&=64M,\\
 k&=m+M, & T&=R^{48}, & W&=R^{72},\\
 U&=R^{80}, & B&=R^{128}, & \Delta&=R^{256},\\
 a&=8n, & h&=ag, & v&=2h^2.
\end{aligned}
\end{equation}
Matrices are over $\Z_q$ unless otherwise specified. Write $\I_s=[-s,s)\cap\Z$,
$|r|_q=\min_{z\in\Z}|r-zq|$, and $[r]$ for the low-bit-first digits of the
canonical residue in $[0,q)$. Stack these digits by coordinate for a column
and apply the operation columnwise to matrices. Define
\[
 G=I_{n+1}\otimes(1,2,\ldots,2^{w-1}),\qquad
 \tau=(q/2)e_{n+1},\qquad d_\Delta=\Delta e_{n+1}.
\]
Here $e_{n+1}$ is the last unit column. Thus $G[Z]=Z$ for columns of height
$n+1$ and $2\tau=0$. For a residue $r$, let $\Read(r)$ be the centered
representative modulo $q/\Delta$ of
$\lfloor((r\bmod q)+\Delta/2)/\Delta\rfloor$, using the half-open centered
interval. Then $|r-\Delta\Read(r)|_q\le\Delta/2$. For a secret column $s$ put
$\nu_s=(-s^T,1)$.

\paragraph{Field and sharing.}
Starting at $\mathbb F_2$, while the field size is at most $N$, adjoin a
root of $X^2+X+d_0$ for the first $d_0$ outside the image of $z\mapsto z^2+z$.
This additive map has kernel $\{0,1\}$, so the image is proper, and the
quadratic has no root and is irreducible. We order elements by their integer
encodings in the recursive binary basis, constant coefficient first. Each extension
squares the size, so the final field $F$ has size $p=2^f$ with $N<p\le N^2$.
Exhaustive choices and arithmetic take polynomial time. The first $N$
nonzero points $\alpha_i$ index the servers. Messages in $F^\lambda$ have $d=\lambda f$ bits;
addition is XOR. In particular $d\le n^2$ since $f\le2\log_2 N\le n$.

For $t$ distinct points $\beta_j$ the Lagrange polynomials
$\prod_{r\ne j}(X-\beta_r)/(\beta_j-\beta_r)$ interpolate any prescribed
values in degree less than $t$~\cite{shamir}. Uniqueness follows by factoring
out each root of a difference. With the constant fixed and remaining
coefficients uniform, evaluations at $u<t$ distinct nonzero points are
independent uniform: complete these points and zero to $t$ points to count
$p^{t-1-u}$ completions per scalar. Vector polynomials use this rule in each
coordinate.

\paragraph{Conventions.}
Unless stated otherwise, random bits are independent and fair. All uncapped
uniform draws have power-of-two support. A residue occupies $w$ bits. For a
finite interval we subtract the lower endpoint and use the minimum fixed
width. Server $i$ has code $i-1$ in $\lceil\log_2 N\rceil$ bits. Matrices
are encoded by columns and tuples in increasing index order, with low bits
first. Parsing checks lengths, ranges and order and must consume the entire
input. No suffix is ignored.

\subsection{One uniform secret}

A decision instance consists of rows $(A_j,b_j)$ with uniform independent
$A_j\in\Z_q^{1\times n}$. In the genuine law $b_j=A_js+e_j$ for one
independent uniform $s\in\Z_q^n$, with each $e_j$ a sum of $n^2$ differences
of independent fair bits, fresh for every row. In the uniform law all
responses are independent uniform. No coefficient vector is excluded.
The sole computational assumption is decisional plain LWE~\cite{regev}
for these distributions and polynomially many rows, against the relevant
class of algorithms. For a test $\mathcal D$ write
\[
 \Gap(\mathcal D)=\Pr[\mathcal D(\mathrm{LWE})=1]
                  -\Pr[\mathcal D(\mathrm{uniform})=1],\qquad
 \Adv(\mathcal D)=|\Gap(\mathcal D)|.
\]
A genuine matrix of width $l$ has $l$ full genuine rows as columns. Under its
secret $s$, each entry of the product on the left by $\nu_s$ has magnitude
at most $E_0$. Such a product will be called a residual.

\begin{lemma}[Independent blocks]\label{lem:blocks}
One decision instance suffices to switch any specified partition of its
rows between independent genuine blocks and uniform blocks.
\end{lemma}
\begin{proof}
All rows in a block must still share a secret after the shift.
For block $i$ we draw an independent uniform column $h_i\in\Z_q^n$ and add
$A_jh_i$ to each response in the block. Conditional on $s$, the new secrets
$s+h_i$ are independent uniform with a joint law independent of $s$. Under
uniform input, translation preserves uniformity even given the shifts.
Rows required to have a common secret stay in a single block. The procedure
does not need the resulting secrets.
\end{proof}

\section{Authentication and public evaluation}\label{sec:programs}

The proof distinguishes tags that encode a certified path from those that
do not. Yet a server must compute the tag matrix from public data alone,
without the secret that reads the tag.

\subsection{Records and one-time keys}\label{sec:auth}

The matrices $H_j\in\Z_q^{n\times L_H}$, $1\le j\le a$, are independent
and uniform. The hash function zero-extends the role and payload to $L_H$
bits, applies each $H_j$ to this column and concatenates the product digits to get
$h$ bits. The two-bit roles are $00$ for an opening string, $01$ for an ordered
pair of child keys, $10$ for a leaf label, and $11$ for a ciphertext body.
Each role has a single payload length. To accommodate the longest record we need
\[
 L_H=2+\max(2h,2v,|\body|),
\]
where Section~\ref{sec:scheme} gives the body length independently of $L_H$.
If two distinct records have the same digest, subtracting their padded
columns gives a nonzero vector $z\in\{-1,0,1\}^{L_H}$ with $H_jz=0$ for
every $j$. Scans may omit the zero suffix.

In the one-time signature~\cite{lamport}, the secret consists of independent
uniform $2h$-bit strings $X_{j,b}$, $1\le j\le h$, $b\in\{0,1\}$. Their
role-$00$ hashes form the verification key. The signer reveals the $h$ strings
selected by the digest bits of the record. The verifier checks the hash of
each string against the selected entry. The public key and signature each
have $v$ bits.
A generated key occurrence signs at most one record. No separate signature
assumption is made.

Only comparison experiments retain the signing secret of such a root key
$V_*$. To certify a one-time encryption label $V$, the signer follows its
$v$ bits from the root. On first expanding an internal node it generates two
independent child keys, signs their ordered public pair there and stores the
record for reuse. Each bit selects the next child. The leaf signs the
role-$10$ label $V$ once and reuses that signature thereafter. A path lists
both child keys and the parent signature at each step, then the leaf signature.
Its length is $b_\pi=3v^2+v$. From $V_*$ the verifier checks the records along
$V$ and the leaf signature. Only visited nodes and their children need to be
generated. Real parties never send paths.

\subsection{Branching program identities}

Consider a binary acyclic branching program with hidden input bits $\xi_j$.
Public inputs fix the graph; internal nodes read one hidden bit. Each bit
has a public $(n+1)\times M$ matrix $B_j$. For bit output the terminal
matrices are $0,G$. A read of bit $j$ with child values $Y_0,Y_1$ returns
\begin{equation}\label{eq:recursion}
 Y=Y_0+B_j[Y_1-Y_0].
\end{equation}
In reverse topological order each node needs only one evaluation. The rule
also works for a single terminal column and requires no hidden input.

\begin{lemma}[Public recursion]\label{lem:recursion}
Suppose each path has at most $T$ hidden reads and $Y_*$ is the terminal
selected by $\xi$.
\begin{enumerate}
\item If $B_j=AR_j+\xi_jG$, with $A$ of width $m$ and $R_j$ binary of size
$m\times M$, the root is $Y_*+AP_*$, where an integer $P_*$ of maximum entry
magnitude at most $MT$ is computable given the masks and $\xi$.
\item If $B_j=B_j^0+\xi_jG$ with all $B_j^0$ genuine under one secret $s$,
the residual of the root minus $Y_*$ under $s$ has magnitude at most $E_0MT$
per column.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $G[Y_1-Y_0]=Y_1-Y_0$, the node value is the selected child plus
$(B_j-\xi_jG)[Y_1-Y_0]$. In the first case the integer representation starts
at zero at each terminal. A read adds $R_j[Y_1-Y_0]$ to the representation
of the selected child, increasing the bound by
at most $M$ per entry. In the second case the circular triangle inequality
bounds each additional residual by $E_0M$. Iteration gives both statements
even for arbitrary public arguments.
\end{proof}

\subsection{The tag matrix}\label{sec:tag}

A raw tag $\tagdata=(J,y)$ consists of $b_\pi$ full rows, with $J$ of width
$n$ and $y$ a column. The first program has $g+1$ hidden input bits: an
enable bit and the digits of $\theta\in\Z_q^n$. The program decodes a path
by testing whether each residue of $y-J\theta$ lies in $[q/4,3q/4)$. Its
output is $f_*=1$ exactly when it is enabled and the path certifies $V$
under $V_*$. Public evaluation of \eqref{eq:recursion} on the $B_j$ with
arguments $V,\tagdata$ gives $V_D$, the second block of the tag matrix
\begin{equation}\label{eq:D}
 D=[A\mid V_D].
\end{equation}
Under the first representation in Lemma~\ref{lem:recursion},
$V_D=AP_*+f_*G$. If $A$ is genuine and $f_*=0$, every column of $D$ has
residual at most
\begin{equation}\label{eq:ED}
 E_D=E_0(1+mMT)\le R^{60}.
\end{equation}
If $f_*=1$, even for uniform $A$, the analysis has the integer lift
\begin{equation}\label{eq:lift}
 L_D(z)=\binom{-P_*[z]}{[z]},\qquad DL_D(z)=z,\qquad
 \|L_D(z)\|_\infty\le M^2T\le R^{56}.
\end{equation}
Indeed the two terms involving $AP_*$ cancel, leaving $G[z]$. The lift of
zero is zero. Only comparison algorithms use this lift.

\paragraph{Uniform implementation.}
The scan proceeds in increasing index order, recomputing bits rather than
storing a long digest or path. For each path record a modular row sum gives
a digest bit and hence selects an opening. A row sum for each hash bit checks
it against the current public key, either the root or a previously indicated
child. Each path bit takes at most $g$ hidden reads, giving a total of at most
\[
 1+(v+1)h\big(2v+2+h(2h+3)\big)g\le T.
\]
Here $w\le512(1+\log_2 n)\le n^2$, $g\le R^3$, $M\le2R^3\le R^4$, $m,k,h\le R^5$,
$v\le R^{11}$ and $b_\pi\le R^{23}$ by \eqref{eq:params} and $R\ge64$.
Counters, bit indices and a constant number of residues use $O(\log R)$
bits. Unrolling the scan by time and configuration gives a polynomial-size
graph: we merge identical configurations at equal times and skip deterministic
steps up to the next read or terminal. Here and below we build the full scan
for every key distribution, without simplifying it using hidden bits.

\section{A shared column and a nonlinear equation}\label{sec:equation}

Each local key has its own transport equation, yet all keys for a server
must yield the same integers on a valid ciphertext. A shared column and
a parity constraint tie these equations together.

\subsection{The public linear map}

For every server $i$ and slot $x\in F$ there is a transport matrix $K_{ix}$
of height $n+1$ and width $m$. Write $s=(i,b')$ for bit $1\le b'\le d$ of
row $i$, and let $1\le l\le k$. For a vector polynomial $P$ of degree less
than $t$ and a slope $\gamma\in F^\lambda$, bit $b'$ of
$P(\alpha_i)+x\gamma$ is a binary linear function of the coefficient and
slope bits. Its values on the binary basis form the row $\psi_{sx}$, whose
zero-one entries we interpret as integers.

An integer column $y_*$ lists, in order, the $(t+1)d$ coefficient and slope
coordinates $a_*$, the $k$-vectors $u_{sx}$, and the $m$-vectors $r_{sxl}$,
in lexicographic order within each part. Its length is
$L=(t+1)d+Npd k(1+m)\le R^{16}$. Define the public map, with all seals first,
by
\begin{equation}\label{eq:H}
 \HH y_*=\left(
    (Du_{sx}+\tau\,\psi_{sx}a_*)_{s,x},\quad
    (K_{ix}r_{sxl}+d_\Delta u_{sx,l})_{s,x,l}
 \right).
\end{equation}
Multiplication by $\tau$ uses only parity. The sender transmits one seal $Z_s$
per row bit and one transport $X_{sxl}$ per slot and coordinate. The expanded
column $Y$ repeats each $Z_s$ over all $x$ and leaves the transports
unchanged. Its height is $j_H=(n+1)Npd(1+k)\le R^{13}$.

A \emph{group} consists of the $p$ copies of scalar $u_{sx,l}$ at fixed
$(s,l)$. The physical array $C$ has one column of height $n+1$ per group
and one for each other individual coordinate of $y_*$. There are
$\bar L=L-N(p-1)dk$ columns, ordered by first occurrence. Repeating the group
columns gives $C^+$ of width $L$. The issuer will satisfy
\begin{equation}\label{eq:representations}
 \HH y_*=Y,\qquad C^+=DR_*+d_\Delta y_*^T.
\end{equation}
Here $R_*$ has size $k\times L$. Its representations of one physical column
may differ. Entries of $y_*,R_*$ have magnitude at most $U$ and
$u_{sx,l}\bmod2=\epsilon_{sl}$ is independent of $x$. Neither integer array
is sent. In real encryption the entire opening is common to the group.

\subsection{The nonlinear function}\label{sec:nonlinear}

The second public program uses matrices $E_1,\ldots,E_g$ of size
$(n+1)\times M$. Its hidden input is the digits of a secret $s_A\in\Z_q^n$.
For each $1\le j\le M$ the public arguments are $l_j$ of height $j_H$ and
$Q_j$ of size $(n+1)\times L$. Applying $\Read$ to the entries of $\nu_{s_A}Q_j$
gives an integer column $\widetilde a_j$. The program outputs a bit
$p_j$ that is zero exactly when
\begin{equation}\label{eq:test}
 \widetilde a_j\in\I_{B-U}^{L},\qquad
 \widetilde a_j\text{ is even on all }u\text{ coordinates},\qquad
 \HH\widetilde a_j=l_j.
\end{equation}
After checking range and parity, the program recomputes the entries for
each row of the map. The coefficients of $\HH$ are public. At most $(j_H+1)Lg\le T$ hidden
reads suffice with the logarithmic workspace of Section~\ref{sec:tag}.
Public evaluation of \eqref{eq:recursion} uses the $E_l$ and terminals $0,G_j$,
where $G_j$ is column $j$ of $G$. The resulting columns $V_j$ determine
\begin{equation}\label{eq:challenge}
 \CC\big((l_j,Q_j)_j\big)=\left[\tau+\sum_{j=1}^M V_j\right].
\end{equation}
This is an $M$-bit public computation, not an oracle. We use $p_j$ only to
analyze it.

\subsection{Parity-constrained responses}\label{sec:responses}

Given representations \eqref{eq:representations}, the issuer holds $C$ fixed
for at most $32g$ independent trials. In each trial it draws independent
uniform $a_j\in\I_B^L$, restricting each $u$ coordinate to the even entries,
and independent uniform $S_j\in\I_B^{k\times L}$. The trial computes
\[
 \begin{aligned}
 c&=\CC\big((\HH a_j,\ DS_j+d_\Delta a_j^T)_j\big),\\
 z_j&=a_j+c_jy_*, & b_j&=S_j+c_jR_* .
 \end{aligned}
\]
The issuer accepts the first trial in which all entries of $z_j,b_j$ lie in
$\I_{B-U}$. If none succeeds, it evaluates the formulas once with all nonces
zero. In either case it returns $(C,c,(z_j,b_j)_j)$.

The public check tests the boxes, the $M$ bits of $c$ and the following
condition for a common bit $\epsilon_{sl}$ per group:
\begin{equation}\label{eq:parity}
 z_{j,sx,l}\equiv c_j\epsilon_{sl}\pmod 2\qquad\text{for every }j,s,x,l.
\end{equation}
If some $c_j=1$, the verifier reads the group bit at the first such $j$ and
slot zero. Otherwise evenness suffices for the parity test. In both cases
the verifier also checks
\begin{equation}\label{eq:check}
 c=\CC\left(\big(\HH z_j-c_jY,\ Db_j+d_\Delta z_j^T-c_j C^+\big)_j\right).
\end{equation}
Substitution of \eqref{eq:representations} cancels both shifts exactly.
Even nonces ensure \eqref{eq:parity}; the fallback fits since $2U<B$.
This proves completeness on every tape for every pair of representations
with the stated bounds and parities, without any distributional condition
on the public matrices.

\section{Threshold encryption algorithms}\label{sec:scheme}

The sender supplies the parity-constrained responses. Once the ciphertext
passes the public check, a server can open its row without telling the
verifier which slot it read.

\paragraph{Key generation.}
The dealer generates $H_j,V_*$ as in Section~\ref{sec:auth}, independent
genuine $K_{ix}$ with secrets $s_{i,x}$, and an independent genuine matrix
$A$ of width $m$ with secret $s_A$. The dealer forms $B_j=AR_j$ with fresh
independent uniform binary $m\times M$ masks for all $g+1$ hidden positions.
All positions encode zero, including the enable bit. For the nonlinear test
the dealer forms $E_l=E_l^0+[s_A]_lG$ with all $E_l^0$ genuine under one
independent common secret $s_E$. It publishes the sizes and
\[
 \mathsf{pk}=\big((H_j)_{j=1}^a,V_*,(K_{ix})_{i,x},A,
                 (B_j)_{j=1}^{g+1},(E_l)_{l=1}^g\big).
\]
Independently, the dealer samples a scalar polynomial $S$ of degree less than
$t$ over $F$ with $S(0)=0$ and uniform independent remaining coefficients.
Server $i$ receives privately just the state
\begin{equation}\label{eq:state}
 (i,x_i,s_{i,x_i}),\qquad x_i=S(\alpha_i).
\end{equation}
The dealer erases all other private setup data. No server state includes
the private tag reader, masks, unused transport secrets, $s_A,s_E$, signing
secrets or polynomial coefficients.

\paragraph{Encryption.}
The sender generates a fresh one-time key with public label $V$ and an
independent uniform raw tag $\tagdata$, then computes $D$ by \eqref{eq:D}.
The polynomial $P$ has the message as its constant and independent uniform
higher coefficients. The sender sets $\gamma=0$ and uses the coefficient
and slope bits as $a_*$. For each $s$ it independently draws a uniform
$k$-bit column $\epsilon_s$ and uniform $w_s\in\I_W^k$. The same opening
$u_{sx}=2w_s+\epsilon_s$ serves all $x$, but each transport has a fresh
uniform binary $r_{sxl}$. The sender computes $Z,X$ by \eqref{eq:H}, with
one seal common to all slots of a row bit. It draws a fresh uniform binary
column of height $k$ for each physical column of~$C$ and copies the draw
to every corresponding position of $R_*$. It computes $C$ by \eqref{eq:representations},
generates the responses of Section~\ref{sec:responses} and signs the role-$11$
record with payload
\[
 \body=(\tagdata,Z,X,C,c,(z_j,b_j)_j)
\]
once under $V$. The ciphertext is $(V,\body,\sigma_{\rm sig})$. Its length
is $2v+|\body|$ with
\[
 |\body|=M(b_\pi+Nd+Npdk+\bar L+1)
          +ML(1+k)\lceil\log_2(2(B-U))\rceil .
\]
Thus $L_H\le R^{30}$ since $ML(1+k)\le R^{26}$ and the digit width is at most
$1+128\ell\le w$. The inner path program never hashes the ciphertext body.

\paragraph{Ciphertext validation.}
$\CtCheck$ verifies canonical formatting, the one-time signature and the checks
of Section~\ref{sec:responses} using the actual public matrices and received
fields. It alone determines ciphertext validity.

\paragraph{Share.}
If $\CtCheck$ fails, the server returns failure. Otherwise server $i$ computes
$\Read(\nu_{s_{i,x_i}}X_{s x_i l})$ at every coordinate for its own row,
obtaining one candidate $u_s$ per bit. It returns the index and these integer
vectors if they pass share verification, and failure otherwise. There is no
random tape or added noise.

\paragraph{Share verification.}
Verification requires $\CtCheck$, a matching in-range index, canonical integers
in $[-2B,2B]$ and the parity from \eqref{eq:parity} when available. Each bit must satisfy
\begin{equation}\label{eq:opening}
 Z_s-Du_s\in\{0,\tau\}.
\end{equation}
The two possible differences encode zero and one, respectively. The $d$ bits
give an element of $F^\lambda$. No decryption-share proof is needed.

\paragraph{Combination and full decryption.}
The combiner retains the first passing response per index. If fewer than $t$
distinct indices survive, it returns failure. Otherwise it interpolates at
zero from the $t$ smallest surviving indices. Full decryption applies this
rule to all prescribed honest responses.
Challenge exclusion belongs to the experiment, not to the algorithms.

\section{Simultaneous consistency and honest answer bytes}\label{sec:soundness}

Subtraction tests one opening at a time. Interpolation requires consistency
across rows; changing a local key requires agreement across slots within a row.

\begin{lemma}[Common-column consistency]\label{lem:soundness}
Suppose $A$ and the transports are genuine, the $E_l$ have genuine bases
under a common secret with correct offsets for $s_A$, and the $B_j$ encode
arbitrary bits as in Lemma~\ref{lem:recursion}(1). For every passing ciphertext
with $f_*=0$ there is an integer $\widehat y$ with $\HH\widehat y=Y$ and
$\|\widehat y\|_\infty\le2B$ whose opening coordinates coincide across slots.
For each index all honest slot readers return exactly these openings. Every
accepted response at that index gives the same row of a single polynomial
of degree less than $t$.
\end{lemma}
\begin{proof}
We first locate one response position that works for the entire ciphertext.
The hidden predicates \eqref{eq:test} are evaluated on the arguments
reconstructed in \eqref{eq:check}. By Lemma~\ref{lem:recursion}(2), writing
$p_*=(p_j)_j$ as a bit column,
\[
 \left|\nu_{s_E}\left(\sum_j V_j-Gp_*\right)\right|_q
 \le E_0M^2T\le R^{58}<q/2 .
\]
If $c=p_*$, applying $G$ to \eqref{eq:check} gives
$\sum_j V_j-Gp_*=-\tau$, with residual of magnitude $q/2$. Thus some bit
differs. At $c_j=0$ the second argument in \eqref{eq:check} reads as $z_j$
exactly, because \eqref{eq:ED} and the response bounds give
\[
 kBE_D\le R^{193}<\Delta/4,\qquad 4B<q/\Delta-2 .
\]
The box, the evenness required at zero bits by \eqref{eq:parity}, and the
first argument give $p_j=0$. Therefore there is a $j$ with $c_j=1,p_j=0$.
At this position we recover
\begin{equation}\label{eq:recovered}
 \widehat y=z_j-\widetilde a_j,\qquad
 \HH\widehat y=Y,\qquad \|\widehat y\|_\infty\le2B.
\end{equation}
The last two properties follow from \eqref{eq:test} and the response box;
they do not presume an honest representation of $C$.

For each group $(s,l)$ write $C_{sl}$ for its one physical column. The
rounding residual in the second argument has magnitude at most $\Delta/2$,
and the contribution from $Db_j$ has magnitude at most $kBE_D$. Hence for
\emph{every} slot $x$,
\begin{equation}\label{eq:column}
 |\nu_{s_A}C_{sl}-\Delta\widehat u_{sx,l}|_q\le\Delta/2+kBE_D .
\end{equation}
All the $\widehat u_{sx,l}$ have the same parity by \eqref{eq:test} and
\eqref{eq:parity}. Two different such integers have circular grid separation
at least $2\Delta$: their difference has magnitude between $2$ and $4B$ and
the period exceeds $4B+2$. Twice the radius in \eqref{eq:column} is strictly
less than $2\Delta$, so the integers coincide.

Now \eqref{eq:H} and $2mBE_0<\Delta/2$ force every genuine slot reader to
return these integers. At slot zero the slope vanishes, so the seal equations
give \eqref{eq:opening} with bits of the polynomial obtained by reducing the
coefficient part of $\widehat y$ modulo two. This proves success, including
the parity test. For any two verified openings at the same bit, the residual
of their difference under $\nu_{s_A}D$ has magnitude at most $4kBE_D<q/2$.
Different decoded bits would require magnitude $q/2$. Thus even different
adversarial openings decode to this same row.
\end{proof}

In a real key the enable bit is zero, so Lemma~\ref{lem:soundness} applies
simultaneously to every passing string. Rejected strings fail at every slot.
Interpolation gives the same result for every quorum. On every honest
encryption tape the identities in Section~\ref{sec:responses} ensure acceptance,
the binary transport coins give the original integers by grid reading, and
the seals give $P(\alpha_i)$. Hence combination gives the input $P(0)$,
also for $t=1$ and $t=N$. This proves the correctness and consistency part of
Theorem~\ref{thm:main} without a union bound over ciphertexts or corruptions.

\paragraph{What is unique.}
The statement about identical bytes concerns honest responses. Fixing $D$,
a bit and an opening parity still allows $(2W)^k$ honest openings but at most
$2^M$ seals. Two different openings must agree in image. A ciphertext using
one admits the other in \eqref{eq:opening} with the same parity and value.
Thus integer witnesses need not be unique.

\subsection{Why both the column and its parity matter}

For a finite allowed set $J_0$ of grid integers define
$d(J_0)=\min_{u\ne u'\in J_0}|\Delta(u-u')|_q$, using infinity for a set of
size less than two. For integer radius $H\ge0$, every residue $a_0$ admits
at most one $u\in J_0$ with $|a_0-\Delta u|_q\le H$ exactly when
$2H<d(J_0)$. Sufficiency is the triangle inequality. Otherwise an integer
nearest the midpoint of a shortest arc of a minimizing pair has both
distances at most $\lceil d(J_0)/2\rceil\le H$, including the case of aliases.
In $[-2B,2B]$ the separation is $\Delta$ without parity and $2\Delta$ at a
fixed parity. The radius in \eqref{eq:column} lies between the corresponding
uniqueness thresholds.

For instance, at $q=64$, $\Delta=8$, subtracting a common residue $4$ from
residuals $+1$ and $-1$ at two zero response entries gives $-3,-5$. These
round to $0,-1$, giving proposed integers $0,1$ after subtraction from the
responses. This concerns the local rounding inference only. Requiring even
nonces at all opening coordinates, including zero challenge positions, is
also what made the differing program bit above a one position of $c$.

\subsection{What a final disclosure fixes}\label{sec:disclosure}

The last permitted disclosure explains why the proof needs the answer
bytes. Fix common independent data and a legal ciphertext $C_0$. Write
$R_i(C_0,x)$ for the entire deterministic answer, including failure, at slot
$x$ of index $i$. We compare selectors with constants zero and one. For a set $I$ of $t-1$
exposed indices not containing $i$, the evaluation table has the same law
on either side. Given that table the two polynomials are fixed, with difference
\[
 L_I(X)=\prod_{j\in I}\frac{X-\alpha_j}{-\alpha_j},\qquad
 d_{i,I}=L_I(\alpha_i)\ne0.
\]
The total variation distance between the two joint laws of table and answer
is therefore exactly
\[
 \Pr_{x=S^{(0)}(\alpha_i)}
   [R_i(C_0,x)\ne R_i(C_0,x+d_{i,I})].
\]
Indeed the conditional answers are point masses. Here $S^{(0)}$ has constant
zero, so $x$ is uniform for $t\ge2$ and zero for $t=1$. This identity fixes
the common data; averaging out hidden data can reduce the distance. For
$t\ge2$, equality for all such $I$ is equivalent to constancy on cosets of
the binary span of the $d_{i,I}$, by full support and composition of
translations. Success at only one slot and failure elsewhere gives distance
$2/p$. Even if two answers decode alike, differing bytes give orthogonal
outputs on a blank register at that address, attaining the maximum channel
distance in diamond norm, two.

If two local inputs can range independently over a product domain and each
answer depends only on its own input, equality throughout that product forces
both functions to be constant with the same value: fix each input in turn.
Authentication under a freely generated sender key does not enforce a
relation between those inputs. Our first selector change instead uses
Lemma~\ref{lem:soundness}; the later one occurs only after a separate change
to the service. Neither step requires hiding a polynomial given its constant
and $t-1$ evaluations.

\section{Statistical comparisons for encryption}\label{sec:statistics}

Changing the encryption law must preserve more than the distribution of
the seal. A later corruption can reveal the key for one slot, and the
responses themselves can disclose parity. We therefore compare joint laws.

Write $\alpha=2^{-31g}$, $\zeta=2^{-16g}$ and $\delta=2^{-g}$. Total variation
distance is half the sum of absolute mass differences. Coupling the common
mass identically bounds the change in probability of any final event under
a common continuation. This also applies to classical draws in a quantum
interaction: until the first discrepancy the quantum states and the next
classical outcome laws coincide. We sum costs up to that first discrepancy.

\subsection{Fresh binary products}\label{sec:binary}

\begin{lemma}\label{lem:binary}
For uniform $A'$ of height $n+1$ and width $m$ modulo $q$ or $q/2$, let
$\eta(A')$ be the distance at that matrix of $A'X$ from uniform for fresh
uniform binary $X$. Then
\begin{equation}\label{eq:binary}
 \E\eta(A')\le\tfrac12\sqrt{2^{M-m}}\le\alpha .
\end{equation}
\end{lemma}
\begin{proof}
Distinct binary inputs have a unit difference in at least one coordinate,
so the probability over $A'$ of a collision is the reciprocal of the
output space size $J_0$. Thus the mean collision probability for independent
inputs is $2^{-m}+(1-2^{-m})/J_0$. Subtracting $1/J_0$ gives the expected
sum of squared deviations. Cauchy--Schwarz followed by Jensen gives the
bound using $J_0\le2^M$ and $m-M\ge62g$.
\end{proof}

For $D$ we need only the prefix $A$, conditioning on the other coins. The low
bits of independent uniform power-of-two boxes also supply independent binary
inputs given the higher parts. Translations preserve distance. Modulo $q/2$
we use $A\bmod(q/2)$. At each fixed matrix the bound by its own $\eta$ applies
at every history before a fresh draw. We sum these bounds before averaging
over the original matrix law. Adaptive observations need not leave that law
conditionally uniform.

\subsection{Seals with disclosed parity}\label{sec:fiber}

Fix $q'=q/2$. For $u=2w'+\epsilon$, a seal $Z=Du+\tau b'$ necessarily has
$Z\bmod2=D\epsilon\bmod2$. An independent uniform residue column satisfies
this with probability only $2^{-(n+1)}$. Thus its distance from the
conditional law is at least $1-2^{-(n+1)}$. We must use a uniform element
of the indicated coset, not of the whole space.

\begin{lemma}[Bounded preimages]\label{lem:fiber}
When $f_*=1$ and \eqref{eq:lift} is available, for any such $Z$, parity
vector $\epsilon$ and bit $b'$, one can efficiently return
$u=2w'+\epsilon$ satisfying $Du+\tau b'=Z$, with $w'\in\I_W^k$. Its law
is within $\zeta$ of uniform on these solutions, for every such $D$.
\end{lemma}
\begin{proof}
The prescribed parity reduces the problem to solving
$Dw'=z=(Z-D\epsilon-\tau b')/2$ modulo $q'$. Division of even residues defines
a unique quotient modulo $q'$. Applying \eqref{eq:lift} to the canonical
representatives modulo $q'$ gives a lift $L'$ for this modulus bounded by
$D_0=R^{56}$.

An exact trial starts with uniform $r\in\I_{W+D_0}^k$, computes
$w'=r+L'(z-Dr\bmod q')$, and accepts if $w'\in\I_W^k$. Each solution has
exactly $(q')^{n+1}$ antecedents, one $r=w'-L'(d')$ for each residual $d'$.
All fit, and computing $z-Dr$ distinguishes them. Success thus gives the
uniform law on this set of solutions, called the fiber. Every start in
$\I_{W-D_0}^k$ succeeds, so failure is at most $2kD_0/(W+D_0)<1/2$.

The sampler permits at most $32g$ trials. For each scalar it makes at most
$32g$ independent draws in $\I_{2W}$ and uses the first in range. Each draw
succeeds with probability at least $1/2$ and is conditionally uniform. On
any exhaustion the sampler returns $L'(z)$ itself, a valid answer in the box.
The distance cost is at most
\begin{equation}\label{eq:fibercost}
 (1+32gk)2^{-32g}\le\zeta .
\end{equation}
\end{proof}

For honest uniform $w'$ and given $\epsilon$, Lemma~\ref{lem:binary} bounds
the distance of the seal from $D\epsilon+2Z'$ for uniform
$Z'\in\Z_{q'}^{n+1}$ by $\eta(A\bmod q')$. Conditional on the seal, the
honest opening is exactly uniform on its fiber. This gives a joint comparison
of the seal and the opening at a slot that might subsequently be exposed.

\subsection{Counting successful responses}\label{sec:counting}

Once the parities are fixed, counting removes the remaining dependence on
the representations, up to the probability of exhausting the trials.

\begin{lemma}[Conditional response law]\label{lem:counting}
Fix \eqref{eq:representations}, the public data including $C$, and the actual
parities $\epsilon$. Up to distance $2^{-32g}$ the response has the uniform
law on the boxed solutions of \eqref{eq:check} satisfying \eqref{eq:parity}
with these bits. This law does not otherwise use the representations.
\end{lemma}
\begin{proof}
For each solution $(c,(z_j,b_j)_j)$ the unique trial antecedent is
\[
 a_j=z_j-c_jy_*,\qquad S_j=b_j-c_jR_* .
\]
The $U$ margin ensures membership in the outer boxes. The required entries
of $a_j$ are even, and substitution in \eqref{eq:check} recovers exactly the
nonce computation. Conversely every successful trial gives such a solution.
All antecedents have equal probability. There are $m_r=ML(1+k)\le R^{26}$
scalar nonce entries. Starting them all in $\I_{B-2U}$ suffices regardless
of $c$, also with the even restriction. Trial failure is at most
$2m_rU/B<1/2$. Only exhaustion of the $32g$ trials can change the law.
\end{proof}

Call this conditional distribution the solution kernel, with a fixed default
on an empty set. It is used only in distance inequalities, never sampled by
a decision algorithm. If an issuer uses a fresh binary coefficient column
for a representative of each physical column of $C$, we may now replace $C$
by uniform at cost $\bar L\eta(A)$ before this kernel. Each translation by a
grid multiple is fixed before its column draw. Other representations may
depend on the representative, but no longer enter the kernel. Signing the
result and all subsequent service use a common continuation. No corruption
returns encryption coins. In particular this argument does not treat a unit
translation of $\I_B$, whose distance is $1/(2B)$, as negligible.

\section{Changing the challenge distribution}\label{sec:issuer}

On side $b$ we want to encode both messages while preserving the chosen
sharing at each retained slot $x_i$ of row $i$. We call the other slots
inactive. Even at intermediate keys where consistency may fail, the actual
retained-state algorithms answer every legal service request using only
retained secrets. The exact challenge log and failure conventions stay fixed.

\subsection{The first selector change}\label{sec:firstchange}

We can change $S(0)$ from zero to $b\in F$ at no cost, leaving the other
coefficients independent and uniform. All transport keys are generated in
public order independently of $S$. Lemma~\ref{lem:soundness} gives equality of the entire
answer at every slot, including failure by public rejection. The same holds
for full decryption, hence by linearity on superpositions. Challenge generation
uses no selector. Only corruption then consults $S$.

More explicitly, at a fixed classical history the constraints on $S$ are
exactly its previously disclosed evaluations. After $u$ distinct disclosures
with $u+1<t$, the ratio of the number of completions for each possible next
value to the prior count is $p^{t-2-u}/p^{t-1-u}=1/p$. A repeated query
uses the previous value. Conditional on the common data and table, all
intervening operations are identical. Induction on classical histories
therefore gives equal subnormalized adversary states on each history, even
for quantum computations making the classical choices. For $t=1$ no corruption
is allowed. We make this change \emph{before} changing the public matrices.

\subsection{Changing setup and tags}\label{sec:switches}

A positive comparison means that the earlier minus later output probability
is genuine minus uniform for the corresponding decision test. A negative
comparison reverses this order. The following changes are sequential.

\begin{enumerate}
\item We first replace all $E_l$ by uniform matrices. In this positive
comparison on $gM$ rows, the test uses a common-secret block and adds
$[s_A]_lG$ under either law, since it still knows $s_A$.
\item We can now replace $A$ and all inactive $K_{ix}$ by uniform matrices
in one positive comparison on $m(1+N(p-1))$ rows by Lemma~\ref{lem:blocks}.
The test still forms $B_j=AR_j$. The $E_l$ are uniform, and no switched
secret is used.
\item Replacing the $B_j$ by independent uniform matrices costs
$(g+1)M\alpha$ by \eqref{eq:binary}. The masks have no other use here.
\item With these matrices uniform, the test can change the tags without
knowing the reader secret. It retains the previously unused secret of
$V_*$ from setup for the lazy signer of Section~\ref{sec:auth}. On each
challenge it first generates $V$, certifies it by a path $\pi$ and changes
the raw tag to $(J,y)$ with
\begin{equation}\label{eq:tag}
 y=J\theta+e+\tfrac q2\,\pi,
\end{equation}
where $\theta$ is one common uniform secret and $e$ has fresh decision errors.
This is one negative comparison on $Qb_\pi$ rows. The test consumes successive
blocks for $J$ and the unshifted response, adding the path shift under either law.
The label and path precede the current block. No matrix yet needs $\theta$.
Under uniform input the shifted response is exactly uniform, and the unused
tree has no observable effect.
\item Once we generate \eqref{eq:tag} locally, we can form $B_j=AR_j+\xi_jG$
with fresh masks and $\xi=(1,[\theta])$. This costs $(g+1)M\alpha$ by \eqref{eq:binary},
since the hidden input is independent of uniform $A$. The existing issuer
does not yet use the masks, so the coupling includes all subsequent operations.
Only after this change do we compute private lifts. Since $E_0<q/4$, every
issued tag now has $f_*=1$.
\end{enumerate}

\paragraph{Why the reader is absent.}
Fix a root and label and let $\mathcal L$ be the set of accepting paths of
length $b_\pi$. Given $J,\theta$, thresholding a fresh uniform $y-J\theta$
gives independent fair bits. An exposed enabled reader would accept with
probability $|\mathcal L|/2^{b_\pi}$ there, but with probability one on
\eqref{eq:tag}. Even a disclosed deterministic change of enable bit would
change the state distribution. The order above first removes the dependence
of public matrices on the secret, changes the tag distribution without knowing
that secret, and only then installs enabled offsets with a locally known
secret. State \eqref{eq:state} has no dependency on either reader input.

\subsection{An issuer for both messages}\label{sec:dualissuer}

The new issuer keeps the one-time key and path tag. On input $(m_0,m_1)$ it
sets $\gamma=m_1-m_0$ and draws $P'$ with constant $m_0$ and fresh uniform
higher coefficients. The bits of $(P',\gamma)$ form $a_*$. The intended bit at
$(s,x)$ is bit $b'$ of
\begin{equation}\label{eq:mixed}
 P'(\alpha_i)+x\gamma .
\end{equation}
For each $s$ the issuer draws independent uniform $\epsilon_s\in\{0,1\}^k$ and
$Z'_s\in\Z_{q'}^{n+1}$ and sets $Z_s=D\epsilon_s+2Z'_s$. For every slot,
independently conditional on these data and its intended bit, the issuer
samples $u_{sx}$ by Lemma~\ref{lem:fiber}. It uses fresh uniform binary
$r_{sxl}$ to form the transports by \eqref{eq:H}. This gives the first identity of
\eqref{eq:representations} on all tapes.

Each physical column of $C$ gets a fresh binary $k$-vector $r_0$. An individual
coordinate uses it unchanged. For a group the issuer forms the column from
slot zero and $r_0$. The coefficient vector at slot $x$ is
\begin{equation}\label{eq:grouprep}
 r_0+L_D\big(d_\Delta(u_{s0,l}-u_{sx,l})\big).
\end{equation}
By \eqref{eq:lift} this gives the second identity of \eqref{eq:representations}
for the same physical column, not merely equal column encodings without
known representations. The coefficients have magnitude at most $1+R^{56}$
and the openings at most $2W$, both below $U$. Group parities agree.

The issuer computes the ordinary responses of Section~\ref{sec:responses}
and signs. It works even for genuine $A$ and uses neither a selector nor a side bit.

\subsection{Cost of changing issuers}\label{sec:issuercost}

At this point $A$ and the inactive transports are uniform. We apply
Lemma~\ref{lem:counting} and the physical-column replacement at both ends
of the comparison. With uniform $C$ and the common solution kernel, the
transport coins have no further use except through $X$. We may therefore
replace all inactive $X$ columns at each end by independent uniform columns at total average cost
$2N(p-1)dk\alpha$ by \eqref{eq:binary}. The other opening data, including
the disclosed parities, precede the fresh transport coins.

Conditional on $S$, we couple the polynomials by $P=P'+S\gamma$. Its constant
is $m_0+b\gamma=m_b$ and its other coefficients are independent uniform by
translation. At every retained slot the intended bits of \eqref{eq:mixed}
are precisely those of $P(\alpha_i)$. For each $s$, conditional on $\epsilon_s$,
we change the honest pair $(Z_s,u_{s x_i})$ to the uniform-coset draw and sampled
fiber opening. Section~\ref{sec:fiber} bounds the cost by
$\eta(A\bmod q')+\zeta$. The retained transports are generated from these
openings with the ordinary independent coins. No other opening is now used,
and no alternative representation of $C$ is exposed. Reversing the replacements
at the new end gives a total average cost per challenge of at most
\begin{equation}\label{eq:issuererror}
 e_{\rm iss}=2\cdot 2^{-32g}
  +\big(2\bar L+2N(p-1)dk+Nd\big)\alpha+Nd\zeta .
\end{equation}
For adaptive calls the fixed-matrix version of the bound is summed as in
Section~\ref{sec:binary}. The same $S$ works for every challenge, without
guessing the eventual corruptions. The compared data include the signed
ciphertext, exact log and all subsequent retained-state service.

\subsection{Restoring genuine matrices}\label{sec:restore}

We first restore genuine $A$ and all inactive transports in one negative
comparison of the size of step 2. The enabled $B_j$ formula and the issuer
of Section~\ref{sec:dualissuer} stay in place. The driver knows $\theta$ and the
masks, so \eqref{eq:recursion} and \eqref{eq:lift} suffice even without
$s_A$. All retained keys are known. Next the driver generates $A$ locally with known
$s_A$ and restores genuine bases for the offset $E_l$ in one negative
comparison of the size of step 1. No knowledge of $s_E$ is needed.

At this endpoint Lemma~\ref{lem:soundness} again holds simultaneously when
$f_*=0$, while issued tags have $f_*=1$. No decision algorithm has used a
switched transport secret to answer a query or sampled a counting kernel.

\section{One private comparison for the entire service}\label{sec:private}

At the endpoint of Section~\ref{sec:issuer} let $O_R$ be the retained service
and $O_0$ the service using slot zero at every index. Both use the same checks,
exact prior list and failure codes. For full decryption each combines its own
vector of answers. A differing address must be legal, pass $\CtCheck$ and have
$f_*=1$ by Lemma~\ref{lem:soundness}. This necessary condition includes a
failure on just one side. We do not assume that answers agree on all
programmed tags.

\subsection{Evidence at a differing address}\label{sec:classifier}

\begin{lemma}\label{lem:evidence}
Each differing address determines either a nonzero padded hash difference
$z$ killed by every $H_j$, or an exact guess of an unused one-time string.
In the latter comparison the target occurrence and candidate are selected
before inspecting the unused string itself.
\end{lemma}
\begin{proof}
At a generated key occurrence we compare a verifying record-signature pair
with the one signed there. The pair must differ; for an unused key any
verifying pair qualifies. There are three cases:
\begin{enumerate}
\item For the same record but a different signature, the first changed
opening gives two strings with the same role-$00$ hash, hence a collision.
\item For different records with the same digest, their distinct padded
inputs give a collision.
\item For different digests we take the opening at the first differing bit;
for an unsigned key we take the first selected opening. Its designated
secret string is unused. The candidate is either identical to it or gives a
role-$00$ collision. Selecting the occurrence, bit and candidate does not inspect that
string beyond its already public image.
\end{enumerate}
For a label $V$ already issued in a challenge, we compare with its first such
occurrence. Legality and canonical encoding force the signed pair to differ:
otherwise the ciphertext would be an exact logged challenge. For any other
$V$, the classifier decodes the query tag with the actual $\theta$. Since
$f_*=1$, the result supplies a valid path. From the root the classifier
follows stored children while the signed pair agrees, stopping at the first
different pair or unused signing node. If there were no such node, a logged
leaf would have certified this $V$, contrary to the case. The preceding rule
applies at the stopping node. Equal public key strings never merge generated occurrences;
a matching internal record selects the particular children stored there.
\end{proof}

This classifier uses only the address and fixed private data. It never
updates the tree or log. It can therefore be evaluated coherently without
observing the query.

\subsection{Embedding the decision input}

The reduction generates all endpoint secrets locally. The public $H_j$
are transposes of the coefficient parts of $a$ disjoint consecutive blocks
of $L_H$ rows of one decision input. Their response columns $b^{(j)}$ stay
private and unshifted. A collision passes the private test if and only if
\begin{equation}\label{eq:private}
 |(b^{(j)})^T z|_q\le L_HE_0\qquad(1\le j\le a).
\end{equation}
On genuine input every collision passes simultaneously: $H_jz=0$ eliminates
the secret term and each error is bounded by $E_0$. On uniform input, given
the public matrices, a fixed collision independent of the responses passes
with probability
\begin{equation}\label{eq:privateprob}
 \eta_H=\left(\frac{2L_HE_0+1}{q}\right)^a\le2^{-7g}.
\end{equation}
Some coordinate of $z$ is a unit, and the response blocks are independent
uniform. For the estimate use $L_H\le R^{30}$, $2L_HE_0+1\le R^{33}$ and
$a=8n$, so $479\ell a\ge7g$.

The default service is $O_0$. At a differing address the circuit selects
$O_R$ if the classifier gives an exact guess or a collision passing
\eqref{eq:private}. It computes both answers and the selection into work
registers, XORs the selected answer and reverses all work computations.
Each Boolean gate can be computed into a fresh register
and undone after copying; sequential scans suffice without quantum random
access. No flag, phase or workspace is returned. On genuine input this is
exactly $O_R$ on every basis address and hence on every state. Returning
the final adversary bit gives one positive decision comparison to the
experiment with uniform private responses. No query number is selected.

\section{Removing the private comparison and the selector}\label{sec:center}

The private responses are uniform, but testing them can affect later
queries. We therefore compare calls after a prefix free of private tests.

\begin{lemma}[Canonical prefix]\label{lem:canonical}
Replacing the service with uniform private responses from
Section~\ref{sec:private} by $O_0$ throughout changes the final probability
by at most $2T_o\sqrt\mu$, with $\mu$ defined in \eqref{eq:mu} below.
\end{lemma}
\begin{proof}
To bound the mass of exact guesses we count their possible targets.
Each fresh challenge needs its own one-time key and at most $2v$ new tree
nodes. Counting also the root, the number of allocated secret strings is at
most
\begin{equation}\label{eq:occurrences}
 Z_{\rm count}=2h\big(1+(2v+1)Q\big).
\end{equation}
Fix a query for which all earlier service calls used $O_0$. Missing calls
can be padded by identities. For analysis only, we sample an address from
the query's squared amplitude mass, averaging over classical histories.
Given the public matrices, this address and the classifier preceding
\eqref{eq:private} are independent of the private uniform responses. Thus
the expected mass charged to a passing collision is at most $\eta_H$.

For exact guesses we preallocate independent strings by occurrence number.
Until its first direct use, a string affects the prefix only through its hash,
even in private path generation (which uses hashes and previously opened
strings) and public tag evaluation. The $O_0$ service never runs the classifier.
We stop counting just before first direct use. A guess counts only for an
allocated, unused occurrence selected by Lemma~\ref{lem:evidence} at this call.

Fix the other coins and matrices. For each possible $h$-bit image, the
subprobability distribution of such guesses depends only on the image,
including all quantum measurements and the hypothetical address sample.
For one image the sum, over its preimages, of the probability of guessing
each respective preimage is at most one. Summing over images and dividing
by $2^{2h}$ bounds success by $2^{-h}$, including the selection event.
Unallocated occurrences contribute zero. Together the cases bound the
expected mass of differing addresses by
\begin{equation}\label{eq:mu}
 \mu=\eta_H+Z_{\rm count}2^{-h}.
\end{equation}

At fixed private tape and history, purify the query state $|\psi\rangle$,
including any reference registers. If XOR unitaries $U_1,U_2$ differ on
addresses of total squared mass $u$, let $\Pi$ project onto those addresses.
Then
\[
 \|(U_1-U_2)|\psi\rangle\|
 =\|(U_1-U_2)\Pi|\psi\rangle\|\le2\sqrt u .
\]
For unit vectors $v_1,v_2$, the difference of their rank-one projectors
has nonzero eigenvalues, if any, $\pm\sqrt{1-|\langle v_1,v_2\rangle|^2}$:
its trace is zero, its rank at most two, and the trace of its square is
$2(1-|\langle v_1,v_2\rangle|^2)$. Its positive
eigenvalue is at most $\|v_1-v_2\|$. Any subsequent event pulls back to a
measurement effect between zero and identity, so its probability difference
is bounded by this same quantity. Averaging and using Jensen gives at most
$2\sqrt\mu$ per changed call.

We increase the number of \emph{initial} $O_0$ calls one at a time, leaving
the private test in place thereafter. Each changed call thus has the needed
prefix and a common continuation, including adaptive challenges and
corruptions. Summing proves the claim. We never assume independence after
a private-tested prefix or actually measure an address.
\end{proof}

\paragraph{Equality at the center.}
All transports are now genuine and can be generated in public order
independently of $S$. The issuer of Section~\ref{sec:dualissuer} uses both
messages and no selector or side bit. Slot-zero answers and the log depend
on $S$ only through the preceding history. The remaining direct reads of
$S$ are precisely the disclosures in \eqref{eq:state}. The history induction
of Section~\ref{sec:firstchange} therefore gives exactly equal accessible
evolution at the two centers. This remains true if a legal query becomes
an exact challenge only later. It is not a pointwise identification of the
two programmed retained services.

\section{Single execution and the finite advantage bound}\label{sec:loss}

The two paths end at the same experiment. Combining them in one run requires
the signs in the sum, not estimates of the individual advantages.

\subsection{Signed comparisons}

For each side $b$ let $\mathcal D_{bi}$ be the decision test that returns the
adversary's bit at computational comparison $i$. In order from the real
experiment to the center, the table gives the coefficient $s_i$ of each
genuine-minus-uniform gap and the local data available to the test.
Independent matrices in one entry use Lemma~\ref{lem:blocks}.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lcr>{\raggedright\arraybackslash}X@{}}
\toprule
Change & $s_i$ & Rows & Local data used \\
\midrule
Make $E_l$ uniform & $+$ & $gM$ & $s_A$ for the offsets \\
Make $A$, inactive keys uniform & $+$ & $m(1+N(p-1))$ & Masks, retained secrets \\
Encode paths in tags & $-$ & $Qb_\pi$ & Signer, path, uniform $B_j$ \\
Restore $A$, inactive keys & $-$ & $m(1+N(p-1))$ & $\theta$, masks, lifts, retained secrets \\
Restore bases of $E_l$ & $-$ & $gM$ & $s_A$, enabled tag computation \\
Use uniform private responses & $+$ & $aL_H$ & Endpoint secrets and history \\
\bottomrule
\end{tabularx}
\end{center}

Define
\[
 \begin{aligned}
 J_*&=\sum_{i=1}^6 s_i\big(\Gap(\mathcal D_{0i})-\Gap(\mathcal D_{1i})\big),\\
 e_{\rm side}&=2(g+1)M\alpha+Qe_{\rm iss}+2T_o\sqrt\mu .
 \end{aligned}
\]
The first term of $e_{\rm side}$ covers the two changes of the $B_j$, the
second is \eqref{eq:issuererror}, and the last is Lemma~\ref{lem:canonical}.
Telescoping to the equal centers gives
\begin{equation}\label{eq:telescope}
 |p_0-p_1-J_*|\le 2e_{\rm side} .
\end{equation}
This estimate itself needs no finite query restriction beyond the indicated
simulation resources. In particular, we have not discarded any intermediate
statistical errors.

\subsection{Eliminating the final additive term}

Suppose $Q,T_o\le 2^g$, eventually true for every polynomial budget. By
\eqref{eq:occurrences}, $Z_{\rm count}\le R^{18}2^g$, and $h=8ng$ with
$18\ell+8g\le h$. Thus \eqref{eq:privateprob} and \eqref{eq:mu} give
$\mu\le2^{1-7g}$. The sum of polynomial coefficients in the first two
terms of the side error, before counting challenges, is bounded by
\[
 2(g+1)M+2+2\bar L+2N(p-1)dk+2Nd\le R^{19}.
\]
Using $19\ell+8<g$ and $g\ge196608$ we obtain
\[
 e_{\rm side}\le (1+Q)R^{19}2^{-16g}+2^{2-5g/2}\le\delta/16.
\]
Indeed the first summand is at most $2^{1+19\ell-15g}$, and both summands
are at most $2^{-g-5}$.

One decision input suffices for whichever comparison the reduction selects. It has
\[
 m_{\rm dec}=\max\{1,gM,m(1+N(p-1)),Qb_\pi,aL_H\}
\]
rows, ignoring unused rows on the selected branch. For the precise
unconditioned law of Section~\ref{sec:arithmetic}, the indicator that the
first coefficient vector is zero and the first response has circular
magnitude at most $E_0$ has signed gap
\begin{equation}\label{eq:normalizer}
 h_0=q^{-n}\left(1-\frac{2E_0+1}{q}\right)\ge\delta/2 .
\end{equation}
The coefficient event has probability $q^{-n}=2^{-g}$ under both laws.
Conditional on it the response test always holds in the genuine law and
holds with probability $(2E_0+1)/q$ in the uniform law. This normalization
would not follow for a law conditioning away zero coefficient rows.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The reduction fixes $\sigma\in\{+1,-1\}$ before the experiment. Four
independent fair bits select one of sixteen branches. Twelve branches run
one test $\mathcal D_{bi}$ each, one per side and comparison, complementing
its bit exactly when its gap has negative coefficient in $\sigma J_*$.

On each of the other four branches the reduction runs the adversary once
in an independent real side-zero game, discards its output and returns the
indicator of~\eqref{eq:normalizer}. Complementation negates a signed gap,
so the resulting single machine $\mathcal B_\sigma$ satisfies
\[
 16\Gap(\mathcal B_\sigma)=\sigma J_*+4h_0
 \ge \sigma(p_0-p_1)+4h_0-2e_{\rm side}\ge\sigma(p_0-p_1).
\]
Here $4h_0-2e_{\rm side}\ge15\delta/8$. Taking the better directed bound as
a resource comparison yields
\begin{equation}\label{eq:loss}
 |p_0-p_1|\le16\max_{\sigma=\pm1}\Adv(\mathcal B_\sigma)+0 .
\end{equation}
This is a single-execution $K=16$ bound with zero additive error. It does
not select an orientation from the sample, estimate an advantage, rewind the
adversary, or guess a server, challenge, service call or corruption set.
\end{proof}

\subsection{Resources and scale}

The clock covers one full simulation, including setup and the forward run.
Each challenge needs at most $2v$ new tree nodes, $Npd$ opening samplers
with at most $32g$ attempts and capped scalar draws, $Npdk$ transports and
at most $32g$ nonce trials plus fallback. The scans in Sections~\ref{sec:programs}
and \ref{sec:equation} use polynomial time and logarithmic space, hence
polynomial-size graphs. Per query, polynomial-size circuits can scan the
$Q$ logged ciphertexts and the tree, evaluate both services and the classifier,
and uncompute all work. Only \eqref{eq:private} uses the private response rows
in that comparison. One copy of any independent adversary auxiliary state
suffices, with the same convention for the decision test. The hypothetical
address sample, enumeration of exposures and solution kernels occur only in
the proof. Overhead is polynomial in $n$, the adversary clock and the number
and lengths of calls.

Excluding sizes, the public key has $aL_Hg+v+(Np+1)Mm+(2g+1)M^2$ bits.
A successful share excluding its flag has
$\lceil\log_2 N\rceil+dk\lceil\log_2(4B+1)\rceil$ bits. Even at
$\lambda=64$, $N=t=2$, the key is about $2.48\cdot10^{46}$ bits, the
ciphertext about $2.46\cdot10^{38}$ bits and a share about
$1.28\cdot10^{12}$ bits. These examples indicate size, not concrete security.

\section{Witness indistinguishability and the limit of simulation}\label{sec:scope}

The ciphertext check reveals opening parities. A statement can fix them
without making them easy to predict, so changing witnesses and simulating
without one are different tasks~\cite{gs}.

\begin{definition}[Specialized gap relation]\label{def:gap}
For a statement $\chi=(\mathsf{pk},V,\tagdata,Z,X)$, form $\HH,Y$ as in
Section~\ref{sec:equation}. For an integer bound $\rho$ put
\[
 \mathcal R_\rho(\chi;y_*)\quad\Longleftrightarrow\quad
 \HH y_*=Y,\quad \|y_*\|_\infty\le\rho,\quad
 u_{sx}=u_{s0}\ \text{for all }s,x .
\]
Yes instances have an $\mathcal R_U$ witness. No instances have no
$\mathcal R_{2B}$ witness. The proof fields are $(C,c,(z_j,b_j)_j)$; the
verifier checks their format, boxes, \eqref{eq:parity} and \eqref{eq:check}.
The signature on the complete body is not part of this relation.
\end{definition}

Given any yes witness, the noninteractive prover draws a fresh uniform binary
coefficient vector per physical column, repeating it in $R_*$ over its group.
It computes the columns by \eqref{eq:representations} and responses as in
Section~\ref{sec:responses}. Completeness is perfect even on fallback. For
real keys the argument of Lemma~\ref{lem:soundness} uses no signature:
\eqref{eq:recovered} and \eqref{eq:column} give a relaxed witness for every
accepting transcript. Thus soundness on no instances is information-theoretic.

In the WI experiment, the statement $\chi$ must contain the public key
supplied to the observer, not a replacement key of its choice.

\begin{proposition}[Computational WI under honest public keys]\label{prop:wi}
Under the decision assumption, after seeing an honestly generated public
key an efficient observer may choose a statement and two $\mathcal R_U$
witnesses. The two resulting proof distributions are computationally
indistinguishable, also with the observer's retained auxiliary state.
\end{proposition}
\begin{proof}
Both experiments abort unless the two witnesses are valid for the same
statement. All transports stay genuine throughout. For either witness, the transport
equations and $mUE_0<\Delta/2$ imply
\[
 u_{sx,l}^{(0)}=\Read(\nu_{s_{i,x}}X_{sxl})=u_{sx,l}^{(1)}.
\]
Indeed $U$ lies strictly inside the centered grid period. Thus the parities
are the same, even though the observer need not know a transport secret.

For the first witness we switch the $E_l$ to uniform, then only $A$ to
uniform, still forming the disabled $B_j=AR_j$. As in Section~\ref{sec:switches},
the two decision tests use $gM$ and $m$ rows respectively. Each lets the
observer see the supplied key before choosing the statement. With $A$
uniform we apply Lemma~\ref{lem:counting} and replace the physical $C$ columns
by uniform ones via Lemma~\ref{lem:binary}. The public statement and common
parities now give the same solution kernel for both witnesses. We reverse
both statistical changes for the second witness. The total statistical cost
is at most $2\bar L\alpha+2\cdot2^{-32g}$. The fixed-matrix argument allows
adaptive statement choice. Reverse decision comparisons restore $A$ and
then $E_l$. This proves WI without adding parity to the statement.
\end{proof}

In the simulation experiment the external public transports are drawn by
honest key generation and then held fixed. Probabilities average over this
draw, not a worst-case choice. Given the public sizes and these
transports, the simulator may prepare the remaining parameters and retain
private advice. It then receives $\chi$ and even the sharing polynomial $P$,
but no transport secrets. The environment keeps the issuer's private tape,
including the opening coins $(w_s,\epsilon_s)_s$ and transport masks
$(r_{sxl})_{s,x,l}$, to itself.

\begin{theorem}[Separation from auxiliary-input zero knowledge]\label{thm:separation}
For the statement in Definition~\ref{def:gap} with externally generated
genuine transport keys, the parity-constrained check is not auxiliary-input
zero knowledge under the decision assumption. This holds even if the simulator
can prepare all other public parameters and private advice efficiently from
the external public transports before the fresh opening coins are drawn.
\end{theorem}
\begin{proof}
The environment rejects ill-shaped parameters, chooses a fresh label and
raw tag, and makes $(Z,X)$ by honest encryption. It fixes a row bit $s$ and
rejects unless $c$ contains a one. At the first such position it compares
the $k$ parities for $s$ with the saved tape.
On real parameters, Lemma~\ref{lem:soundness} ensures a one exists and
\eqref{eq:parity} makes this test succeed with probability one.

For any such simulator, success is at most
\begin{equation}\label{eq:separation}
 \Adv(\mathcal D_{\rm par})+Npdk\alpha+2^{M-k}.
\end{equation}
To see this, one decision comparison supplies all $Np$ transports from
$Npm$ rows by Lemma~\ref{lem:blocks}. Its driver runs parameter preparation,
generates the statement with known coins and checks the parity prediction.
With uniform transport matrices we replace all $X$ columns by uniform using
\eqref{eq:binary}, conditioning on the openings before the fresh binary
products. The fixed-matrix cost averaged over the matrices is at most
$Npdk\alpha$.

We condition on all independent data, including the other openings and the
high part $w_s$. The target $k$ uniform bits affect the simulator's input
only through a seal of at most $M$ bits, namely $Z_s$. All parity preimages
of that seal give the same input, so their respective guessing probabilities
sum to at most one.

There are at most $2^M$ seals, so the success probability is at most
$2^{M-k}$. This proves \eqref{eq:separation}, negligible under the stated
assumption, in contrast with the real test.
\end{proof}

\begin{remark}[Architectural scope]
Giving the simulator the parities or letting it replace the transports and
keep their secrets changes the question in Theorem~\ref{thm:separation}.
Proposition~\ref{prop:wi} establishes computational WI under honest keys
for this gap relation. The specialized noninteractive proof belongs to the
ciphertext, not the share. We assume no external general-purpose proof primitive.
\end{remark}

Neither result enters \eqref{eq:loss}. The privacy reduction constructs integer
representations with the required parities. Its only genuine errors are the
bounded decision errors in the matrices and \eqref{eq:tag}. We count nonce
antecedents and sample fibers by exact lifts. Neither step adds decryption
noise or assumes negligible distance under translation of polynomial-width noise.

\paragraph{Finite checks.}
The thirteen deterministic groups in \texttt{verify.py} test finite examples
of the parameters, secret shifts, binary products, selector translations,
adaptive disclosures, grid and parity bounds, conditional fibers, retained-slot
laws, response counts, both public recursions, authentication evidence, the XOR
norm estimate and signed accounting. They neither implement the full scheme
nor certify the LWE assumption or the general proof.

Group~4 inserts \texttt{None} on exact challenge replay without checking a log.
Groups~6 and~8 count preimages outside the sampler bounds without testing
caps or fallback; group~8 uses a toy challenge. Group~10 supplies the path
bit without authentication and fixes nonces for two slots. Group~13 uses
synthetic $h_0=1/16$ and identical signs for input order and branch coefficients.
It checks the accounting, not the comparison directions.

A quorum needs agreement on the message. When we first change the selector,
each server's honest reply stays the same byte for byte. The shared column
and parity check ensure this even when a bit has several valid openings.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\pdfbookmark[1]{References}{references}
\linespread{1.19}\selectfont

\end{document}